\documentclass[10pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[a4paper,margin=0.95in]{geometry}
\usepackage{titling}
\posttitle{\par\end{center}\vskip 0.2em}
\predate{}
\postdate{}

\usepackage{amsmath,amssymb,amsthm}
\usepackage{microtype}
\usepackage[hidelinks,pdftitle={The Expected Maximum Load of Linear Hashing is At Most n\textasciicircum(1/4+o(1))},pdfauthor={Or Zamir}]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{claim}[theorem]{Claim}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\F}{\mathbb F}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\E}{\mathbb E}
\newcommand{\eps}{\varepsilon}
\newcommand{\ML}{\operatorname{ML}}
\newcommand{\1}{\mathbf 1}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\ls}{\lessapprox}
\newcommand{\gs}{\gtrapprox}
\newcommand{\abs}[1]{\left|#1\right|}
\newcommand{\norm}[1]{\left\|#1\right\|_2}
\title{The Expected Maximum Load of Linear Hashing\\is At Most $n^{1/4+o(1)}$}
\author{A note by Or Zamir (Tel Aviv University)\\[2pt]{\normalsize\itshape Written with ChatGPT}}
\date{}
\begin{document}
\maketitle
\begin{abstract}
We show that the expected maximum load of linear hashing of $n$ distinct keys into $m=\Theta(n)$ buckets
is at most $n^{1/4+o(1)}$, whenever the prime $p$ used for hashing satisfies $p\ge n^{10000}$. This
improves the $\widetilde O(n^{1/3})$ upper bound of Knudsen for this range of $p$. Our bound holds for
$h_{a,b}(x)=((ax+b)\bmod p)\bmod m$ even if $b$ is chosen adversarially after seeing the random choice
of $a$. We use the connection between linear hashing and a density variant of arithmetic Kakeya shown by
Zamir~\cite{Z}. As a corollary, we also obtain improved lower bounds on the size of arithmetic Kakeya
sets.
\end{abstract}

\begin{quote}
\small
\noindent\rule{\linewidth}{0.3pt}\par\vspace{3pt}
\noindent\textbf{About this note.} The results and proofs in this note were developed with very substantial assistance from OpenAI's ChatGPT 6. 
The writing is mostly AI-led as well. 
This note is not intended for publication.
\end{quote}

\section{Introduction}

Suppose we hash $n$ distinct keys into $m=\Theta(n)$ buckets. How many keys do we expect to find in the
fullest bucket? For a uniformly random hash function the answer is $\Theta(\log n/\log\log n)$. For a
universal family of hash functions it is easy to obtain an upper bound of $O(\sqrt n)$. Indeed, the
expected number of pairs of keys that collide is $O(n^2/m)=O(n)$, and a single bucket containing $k$
keys already accounts for $\binom{k}{2}$ such pairs.

In this note we consider the textbook example of a universal family of hash functions, commonly referred
to as \emph{linear hashing}. For a prime $p$ and $a,b\in\F_p$, let
\[
                 h_{a,b}(x)=((ax+b)\bmod p)\bmod m.
\]
For an integer $r>0$ we denote $\{0,1,\ldots,r-1\}$ by $[r]$ and identify $\F_p$ with $[p]$. For a set
of keys $X\subseteq\F_p$ and a hash function $h\colon\F_p\to[m]$, denote the maximum load by
\[
          \ML(h,X)=\max_{i\in[m]}\abs{\{x\in X:h(x)=i\}}.
\]

For $a$ and $b$ chosen independently and uniformly at random from $\F_p$, Knudsen~\cite{K} improved the
$O(\sqrt n)$ upper bound on the expected maximum load to $\widetilde O(n^{1/3})$. Recently,
Zamir~\cite{Z} and, independently, Bakshi, Conway, Koml\'os, Kuszmaul and Westover~\cite{B} showed that
the expected maximum load can be as large as $n^{\Omega(1/\log\log n)}$.

We improve the upper bound when the universe size $p$ is sufficiently large.

\begin{theorem}\label{hash}
Let $X\subseteq\F_p$ be a set of $n$ keys, where $p\ge n^{10000}$ is prime, and let $m=\Theta(n)$. Then
\[
              \E_a\left[\max_{b\in\F_p}\ML(h_{a,b},X)\right]
                            \le n^{1/4+o(1)},
\]
where $a$ is chosen uniformly at random from $\F_p$.
\end{theorem}

In particular, the bound holds for every fixed $b$, including $b=0$. The constant $10000$ was chosen for
convenience. The $o(1)$ term is independent of $p$.

We use the characterization of the maximum load of linear hashing in terms of arithmetic progressions
given in~\cite{Z}. In Section~\ref{overview} we describe this characterization and give an overview of
the proof. In Section~\ref{mainproof} we prove the upper bound using three lemmas, which we then prove
in Sections~\ref{triples}--\ref{recover}. We give the implication for arithmetic Kakeya in
Section~\ref{kakeya}.

\section{Overview}\label{overview}

\subsection{The keys in the fullest bucket}

Fix $a\ne0$ and $b$, and consider a bucket $i$. What do we know about the keys mapped to $i$? For every
such key $x$ we have $(ax+b)\bmod p=i+jm$ for some $j\in[\lceil p/m\rceil]$. It follows that
\[
                   x=\frac{i-b}{a}+j\cdot\frac ma\qquad\text{in }\F_p.
\]
In particular, even if we choose both $b$ and $i$ after seeing $a$, the common difference $d=m/a$ of
this progression is fixed by $a$. Distinct choices of $a$ give distinct common differences.

Following~\cite{Z}, we say that $X$ is \emph{$(L,K)$-rich} in a set $\Delta\subseteq\F_p^*$ of
differences if for every $d\in\Delta$ there are $c_d\in\F_p$ and $J_d\subseteq[L]$ of size $K$ such that
\[
                 B_d=\{c_d+jd:j\in J_d\}\subseteq X.
\]
We call $c_d+d[L]$ the progression corresponding to $d$, and refer to $j$ as the position of the key
$c_d+jd$ in the progression. The set $J_d$ can be an arbitrary subset of $[L]$, and can be different for
every $d$.

It will be convenient to always have exactly $nL$ differences. To see why we can assume this, suppose
that for $D$ choices of $a$ we can place $k$ keys in the same bucket. If $D$ is small, we can simply
partition each of the corresponding progressions into shorter progressions, keeping the part containing
the largest number of keys. We formalize this simple observation below.

\begin{lemma}\label{rich}
Let $X\subseteq\F_p$ be a set of $n$ keys, where $p\ge n^{10000}$ is prime, and let $p/(2n^2)\le L\le
p/n$. If $X$ is $(L,K)$-rich in $nL$ distinct nonzero differences, then $K\le n^{1/4+o(1)}$.
\end{lemma}

\begin{proof}[Proof of Theorem~\ref{hash} assuming Lemma~\ref{rich}]
Denote $\max_b\ML(h_{a,b},X)$ by $M(a)$. Fix $1\le k\le n$ and let $D$ be the number of $a\ne0$ for
which $M(a)\ge k$. We show that
\begin{equation}\label{tail}
                          k\cdot\frac Dp\le n^{1/4+o(1)}.
\end{equation}
If $D<p/n$, the left hand side is at most one. Otherwise, let $L=\lfloor D/n\rfloor$. For each of these
$D$ choices of $a$, partition the progression corresponding to the fullest bucket into
$O(p/(nL))=O(p/D)$ consecutive blocks of length at most $L$. One of them contains $\Omega(kD/p)$ keys.
As $D\ge nL$, Lemma~\ref{rich} gives~\eqref{tail}.

Finally, the contribution of the $a$'s for which $k\le M(a)<2k$ to the expectation is at most $2kD/p$
for $a\ne0$. Summing over powers of two and adding $n/p$ for $a=0$ proves the theorem.
\end{proof}

\subsection{Where does the fourth root come from?}

The proof will proceed by shortening the progressions. To see what we hope to gain by doing so, suppose
that we could shorten them all the way to $L=K$, keeping $nK$ distinct differences. In other words, we
have $nK$ complete arithmetic progressions of length $K$ in $X$. Assume for now that every pair of
distinct keys occurs in at most one of them. We ignore factors of $n^{o(1)}$ throughout the overview.

Counting pairs as in the introduction, we now get $nK\cdot K^2\le n^2$, or $K\le n^{1/3}$. To improve
this bound, consider two keys $x,y$ whose positions in the progression have the same parity. Their
average $z=(x+y)/2$ is also a key in the progression. Thus, to account for the pairs we counted, $X$ has
to contain about $nK^3$ three-term arithmetic progressions.

An $n$-element set can certainly contain $\Theta(n^2)$ three-term arithmetic progressions. For example,
take $X=[n]$. The crucial observation is that we can restrict our attention to the keys that occur in
many of the given progressions. The average key occurs in $K^2$ progressions. Call a key \emph{popular}
if it occurs in at least $K^2/100$ of them. Discarding the other keys loses only a small fraction of the
triples we counted.

We show in Section~\ref{triples} that the popular keys contain at most $n^2/K$ three-term arithmetic
progressions. We thus obtain
\[
                    nK^3\le \frac{n^2}{K},\qquad\text{or}\qquad K\le n^{1/4}.
\]

Why does popularity help? Let $P$ be the set of popular keys and let $r(u)$ count the ways to write
$u=x-y$ with $x,y\in P$. By Cauchy--Schwarz, the number of three-term arithmetic progressions in $P$ is
at most $(n\sum_u r(u)^2)^{1/2}$. We therefore want to show that $\sum_u r(u)^2\le n^3/K^2$.

Pick one of the $nK$ progressions uniformly at random. Count the ways to write $u=x-y$ with $y\in P$ and
$x$ in the chosen progression. Each popular $x$ belongs to the progression with probability at least
$K/(100n)$, so the average of this count is at least $r(u)K/(100n)$.

After slightly enlarging the progressions, we show that moving their starting points to zero can only
increase the sum of squares of these averages. We can now use the fact that the common differences are
distinct. We bound the sum of squares by $O(n)$ using a bound on the number of representations of an
element as a small integer multiple of a common difference (Lemma~\ref{dilate}).

\subsection{What if most positions are missing?}

Even if $K$ is very large, $J_d$ need not contain a single three-term arithmetic progression. The
observation that allows us to handle this case is that the sparser the sets $J_d$ are, the more
progressions we have to begin with. Write $H=L/K$. We now have $nL=H\cdot nK$ progressions, so we can
afford to count $H$ times as many triples.

How can we find a substitute for the midpoint? Group the positions of the $K$ keys according to their
residues modulo a prime $q$ of order $K$, say between $K/256$ and $K/16$.\footnote{Here and in
Section~\ref{shorten} we use the fact that there are $\Omega(r/\log r)$ primes between $r/16$ and $r$
for sufficiently large $r$. Let $\theta(r)=\sum_{q\le r,\ q\ {\rm prime}}\log_2 q$. Since the product of
the primes between $s$ and $2s$ (excluding $s$) divides $\binom{2s}s\le 2^{2s}$, summing over powers of
two gives $\theta(r)\le4r$. On the other hand, for $s=\lfloor r/2\rfloor$, we have $\log_2\binom{2s}s\ge
2s-\log_2(2s+1)$. Each prime $q$ contributes at most $\lfloor\log_q(2s)\rfloor$ factors, by counting
multiples of each $q^i$ in the factorials. Hence $\theta(r)\ge r-O(\sqrt r\log r)$, which suffices.}
Consider three distinct keys $x,y,z$ in the same group. The differences between their positions are
divisible by $q$. Dividing by $q$ we get
\[
             y-x=iqd,\qquad z-x=jqd,\qquad |i|,|j|=O(L/K)=O(H).
\]
Thus $i(z-x)=j(y-x)$. For $K\ge n^{1/4}$ and $L$ polynomial in $n$, a pair can be in the same group for
only constantly many such primes, since they all divide the difference of the two positions. Varying $q$
we can thus find such a third key $z$ for about $K^2$ different pairs in each progression.

There are $O(H^2)$ choices of $i,j$. Bounding the number of solutions for each choice separately would
lose a factor of $H$ in our final bound. We use a Fourier argument to bound the number of solutions
among popular keys for all choices together by
\[
                        O\left(H\cdot\frac{n^2}{K}+H^2n^{3/2}\right).
\]
The first term is exactly what we wanted. To handle the second, observe that we counted $nL\cdot
K^2=HnK^3$ distinct pairs of keys. As there are at most $n^2$ pairs, $H\le n/K^3$. In particular, if
$K>n^{1/4}$ then $H<n^{1/4}$. Both terms are then smaller than $Hn^{7/4}$, while we counted more than
$Hn^{7/4}$ pairs.

\subsection{How many times did we count each pair?}

So far we assumed that a pair of keys occurs in at most one progression. In fact, the same pair can
occur in many progressions. If, for example, the $K$ occupied positions are $0,b,2b,\ldots,(K-1)b$, we
can write the same set of keys as a subset of a progression of length $L$ for about $L/K$ different
common differences, by varying $b$ and keeping $bd$ fixed.

We can simply replace each such progression by the progression of difference $bd$ and length $K$. We may
lose a factor of $L/K$ in the number of distinct differences, but we can afford to lose exactly this
factor, as we now need only $nK$ differences.

We show that a similar operation always suffices. First, in Section~\ref{shorten}, we show that we can
reduce the length of the progressions to a polynomial in $n$. Then, in Section~\ref{recover}, we show
that after a further shortening, for almost every pair $x,y$ in a progression we can recover the
difference $j$ between their positions, up to $n^{o(1)}$ possibilities, from $y-x$ alone. This suffices
as $j$ and $y-x$ determine the common difference $(y-x)/j$.

Why can we shorten the progressions in the first place? Suppose we hash $n$ keys into $n$ buckets. If
every four keys were hashed independently and uniformly, the expected number of ordered quadruples of
distinct keys hashing to the same bucket would be at most $n^4\cdot 1/n^3=n$, summed over \emph{all}
buckets. A single bucket with $K\gg n^{1/4}$ keys already contributes more than that. We show that
quadruples violating this estimate satisfy short linear relations, and use these relations to shorten
the progressions.

For the second step, suppose $y-x=jd=j'd'$. We can move from $d$ to $d'$ by multiplying by $j/j'$. We
show, using a random walk on the progressions, that if there were many choices of $j'$ we would obtain
too many distinct products of such fractions.

\clearpage
\section{Bounding the maximum load}\label{mainproof}

By Section~\ref{overview}, to prove Theorem~\ref{hash} it remains to prove Lemma~\ref{rich}. Throughout
the proof $X$ is a set of $n$ keys in $\F_p$ and $p\ge n^{10000}$ is prime. We write $A\ls B$ if $A\le
n^{o(1)}B$, and $A\gs B$ if $B\ls A$. We count ordered pairs of distinct keys unless specified
otherwise.

Our first two lemmas allow us to replace the given progressions by shorter ones. In both lemmas the
number of distinct differences we require is proportional to the \emph{new} length.

\begin{lemma}[Shortening the progressions]\label{short}
Suppose $X$ is $(L,K)$-rich in $nL$ differences, where $p/(2n^2)\le L\le p/n$ and $K\ge n^{1/4+\eps}$
for a fixed $\eps>0$. Then, for some $V\le n^{10}$ and $k\gs K$, $X$ is $(V,k)$-rich in $\gs nV$
differences.
\end{lemma}

\begin{lemma}[Bounding the number of repetitions]\label{pairs}
Suppose $X$ is $(L,K)$-rich in $\gs nL$ differences, where $L\le n^{10}$ and $K\ge n^{1/5}$. Then, for
some $V\le L$ and $k\gs K$, $X$ is $(V,k)$-rich in a set $\Delta$ of $\gs nV$ differences. Furthermore,
we can choose the sets $B_d$, $d\in\Delta$, and mark at most $k^2/\log^3 n$ pairs in each $B_d$, so that
every pair of keys is unmarked in at most $n^{o(1)}$ of the sets.
\end{lemma}

Our third lemma bounds the number of triples among the popular keys. For a set $P\subseteq X$ and a
positive integer $H$, denote by $T_H(P)$ the number of solutions to
\[
            i(z-x)=j(y-x),\qquad x,y,z\in P,\quad
               1\le |i|,|j|\le H,\quad i\ne j .
\]
We count the choices of $i$ and $j$ as part of the solution.

\begin{lemma}[Counting triples]\label{triple}
Suppose $X$ is $(V,k)$-rich in a set $\Delta$ of $\gs nV$ differences, where $2\le k\le V\le n$. Let $P$
be the set of keys occurring in at least $k|\Delta|/(100n)$ of the sets $B_d$. For $1\le H\le n/2$,
\[
                   T_H(P)\ls H\cdot\frac{n^2}{k}+H^2n^{3/2}.
\]
\end{lemma}

\begin{proof}[Proof of Lemma~\ref{rich}]
Assume towards a contradiction that $K\ge n^{1/4+\eps}$ for a fixed $\eps>0$. Apply Lemma~\ref{short}
and then Lemma~\ref{pairs}. Denote the resulting length, number of keys per progression and set of
differences by $V,k$ and $\Delta$, respectively. Thus
\[
                 k\ge n^{1/4+\eps/2},\qquad V\le n^{10},
                        \qquad |\Delta|\gs nV
\]
for sufficiently large $n$.

Let $P$ be as in Lemma~\ref{triple}. By definition,
$\sum_{d\in\Delta}|B_d\setminus P|\le k|\Delta|/100$. Thus, for at least half the differences
$d\in\Delta$, the set $B_d$ contains at least $k/2$ popular keys. Fix such a $d$.

For each prime $k/256\le q\le k/16$, partition the popular keys in $B_d$ according to their positions
modulo $q$. The parts of size at most two contain at most $2q\le k/8$ keys in total. Hence we get
$\Omega(k)$ pairs in parts of size at least three. Each pair is counted for only $O(1)$ primes, since
all these primes divide the same nonzero integer of absolute value at most $V\le n^{10}$, and $q\ge
k/256$. Varying $q$ we obtain $\Omega(k^2/\log k)$ distinct pairs. We can discard the marked pairs and
still have $\Omega(k^2/\log k)$ pairs left.

For every remaining pair $x,y$ choose a third popular key $z$ in the same part for one of the primes
$q$. As in the overview, $y-x=iqd$ and $z-x=jqd$ for distinct nonzero integers $i,j$ of absolute value
at most
\[
                              H=\lceil 256V/k\rceil.
\]
Consequently $i(z-x)=j(y-x)$. Each unmarked pair was counted for at most $n^{o(1)}$ differences. In
particular, the number of \emph{distinct} pairs for which we found such a third key is at least
\[
              n^{-o(1)}|\Delta|k^2\gs nVk^2\gs Hnk^3 .
\]

We use this count twice. First, since we have at most $n^2$ pairs, we get $V\ls n/k^2$ and $H\ls n/k^3$.
In particular $V\le n$ and $H\le n^{1/4}$. Second, each pair gives a different solution counted by
$T_H(P)$. By Lemma~\ref{triple},
\[
                 Hnk^3\ls T_H(P)\ls H\cdot\frac{n^2}{k}+H^2n^{3/2}
                                  \ls Hn^{7/4}.
\]
Dividing by $Hn$ we get $k^3\ls n^{3/4}$, contradicting our lower bound on $k$.
\end{proof}

\section{Bounding the number of triples}\label{triples}

For $u\in\F_p$ let $r(u)$ be the number of ways to write $u$ as a difference of two keys in $P$,
allowing the two keys to be equal. Consider first the equation $x+y=2z$. The number of solutions in $P$
is
\[
                  \sum_{z\in P}(\1_P*\1_P)(2z)
                       \le \sqrt n\,\norm{\1_P*\1_P}
                       =\sqrt n\,\norm r .
\]
Here $*$ denotes convolution, i.e., $(f*g)(x)=\sum_y f(y)g(x-y)$, and $\1_P$ denotes the indicator of
$P$. The last equality follows as $x+y=x'+y'$ if and only if $x-x'=y'-y$.

For an arbitrary set of $n$ keys, the trivial bound $\norm r\le n^{3/2}$ is tight up to a constant
factor. We show that for the popular keys we can save a factor of $k$. We then show how to count
solutions for all the ratios $j/i$ together. Both arguments use the following lemma.

\begin{lemma}\label{dilate}
For $1\le J\le 2n$ and $f\colon\F_p\to\mathbb C$ let
\[
                       M_J f(x)=\sum_{1\le |j|\le J} f(jx).
\]
If $f(0)=0$ and $|\supp(f)|\le n^4$, then $\norm{M_J f}\ls \sqrt J\,\norm f$.
The same holds for $M_J^* f(x)=\sum_{1\le |j|\le J}f(x/j)$.
\end{lemma}

By the triangle inequality we would get a factor of $2J$. The lemma says that for a function supported
on a small set we can add its dilations almost as if they had disjoint supports. We prove the lemma at
the end of the section.

We use the Fourier transform $\widehat f(\xi)=\sum_x f(x)\exp(2\pi\mathrm{i} x\xi/p)$, and take averages
when computing norms and inner products of functions of $\xi$. Thus, by orthogonality, $\norm{\widehat
f}=\norm f$. We also use $\widehat{f*g}=\widehat f\,\widehat g$ and $\widehat{M_J^* f}=M_J\widehat f$,
both of which follow by a change of variables.

\subsection{Differences of popular keys}

\begin{claim}\label{popular}
Under the assumptions of Lemma~\ref{triple}, $\norm r\ls n^{3/2}/k$.
\end{claim}

\begin{proof}
Choose $d$ uniformly at random from $\Delta$. A popular key belongs to the progression $c_d+d[V]$ with
probability at least $k/(100n)$. We would like to use the fact that we have many different choices of
$d$. The difficulty is that the starting point $c_d$ may depend arbitrarily on $d$.

To get rid of the starting points, we give the positions in the progression slightly different weights. Let
\[
       w_d=\frac{1}{2V}\,\1_{d[2V]}*\1_{-d[2V]} .
\]
Thus $w_d(jd)=1-|j|/(2V)$ for $|j|<2V$, and $w_d$ vanishes elsewhere. We chose these weights for two
reasons. First, $w_d$ is at least $1/2$ at every point of $d[V]$. Second, $\widehat
w_d=|\widehat{\1_{d[2V]}}|^2/(2V)$ is nonnegative.

Let $f(x)=\E_d[w_d(x-c_d)]$ and $w(x)=\E_d[w_d(x)]$ be the averages with and without the shifts,
respectively. The two observations give
\[
              \1_P(x)\le \frac{200n}{k}f(x),\qquad
              |\widehat f(\xi)|\le \E_d[\widehat w_d(\xi)]=\widehat w(\xi).
\]
As $r=\1_P*\1_{-P}$, by the first inequality in the original domain and the second in the Fourier domain,
\begin{equation}\label{remove}
           \norm r\le \frac{200n}{k}\norm{f*\1_{-P}}
                    \le\frac{200n}{k}\norm{w*\1_{-P}} .
\end{equation}

It remains to bound the norm of the unshifted average convolved with $\1_{-P}$. The contribution of
$w(0)=1$ has norm $\sqrt{|P|}$. For the other points, let $\mu=\1_\Delta/|\Delta|$ and
$w'=w-\1_{\{0\}}$. Then
\[
         0\le w'(x)\le\sum_{1\le |j|<2V}\mu(x/j).
\]
Each $d\in\Delta$ is of the form $(y-x)/j$ for two keys and some $0<|j|<V$, so $|\Delta|\le2n^2V$. By
Lemma~\ref{dilate},
\[
           \norm{w'}\ls\sqrt V\,\norm\mu=\sqrt{V/|\Delta|}\ls 1/\sqrt n .
\]
As $w'*\1_{-P}$ is a sum of $|P|$ translates of $w'$, we get $\norm{w*\1_{-P}}\le\sqrt
n+n\norm{w'}\ls\sqrt n$. Plugging this into~\eqref{remove} proves the claim.
\end{proof}

\subsection{Counting all ratios together}

\begin{proof}[Proof of Lemma~\ref{triple}]
Let $F=|\widehat{\1_P}|$, so $F^2=\widehat r$ and $\norm F=\sqrt{|P|}$. By orthogonality, expressing the
indicator of $iz-jy+(j-i)x=0$ as an average of characters, we get
\[
           T_H(P)\le\E_{\xi\in\F_p}\sum_{i,j}
                      F(i\xi)F(-j\xi)F((j-i)\xi),
\]
where the sum is over the choices of $i,j$ in the definition of $T_H$.

Of the three factors in each product, replace the smallest by the largest. This leaves a product of the
form $F(a\xi)^2 F(b\xi)$, where $a,b$ are two of the three indices $i,-j,j-i$. Any two of the indices
determine $i,j$, and both are nonzero and of absolute value at most $2H$. Thus, writing $M=M_{2H}$, we
have
\[
    T_H(P)\le 6\langle M(F^2),MF\rangle
             \le 6\norm{M^*M(F^2)}\,\norm F
             \le 6\sqrt n\,\norm{MM^*r}.
\]
In the last step we went back to the original domain. This is useful since $F$ might be nonzero
everywhere, whereas $r$ is supported on at most $n^2$ points.

Write $r=|P|\1_{\{0\}}+r'$. The contribution of the first term to $\norm{MM^*r}$ is $16H^2|P|$. For the
second term we can apply Lemma~\ref{dilate} twice, as $M^*r'$ still vanishes at zero and is supported on
at most $4Hn^2$ points. Thus
\[
         T_H(P)\ls \sqrt n\left(H^2n+H\norm r\right)
                       \ls H^2n^{3/2}+H\cdot\frac{n^2}k,
\]
where the last inequality follows from Claim~\ref{popular}.
\end{proof}

\subsection{Sums of dilations}

We use the elementary fact that for every fixed $\eta>0$ the number of positive divisors $\tau(t)$ of an
integer $t>0$ is $O_\eta(t^\eta)$. Indeed, for a prime $q\ge 2^{1/\eta}$ we have $\tau(q^a)=a+1\le
q^{\eta a}$. For each of the finitely many smaller primes, $(a+1)/q^{\eta a}$ is bounded independently
of $a$. Multiplying gives the bound. In particular, an integer of magnitude $n^{O(1)}$ has $n^{o(1)}$
ordered factorizations into any fixed number of nonzero integer factors.

For a nonzero rational number $a/b$ in lowest terms we call $\max\{|a|,|b|\}$ its \emph{height}. Two
rational numbers of height at most $R$ that are equal modulo $p$ are equal over $\Q$ if $2R^2<p$, as is
seen by cross multiplication.

\begin{proof}[Proof of Lemma~\ref{dilate}]
Let $S=\supp(f)$. For $x,y\in S$, let $A_{x,y}$ be the number of ways of writing $y/x=a/b$ in $\F_p$
with $1\le |a|,|b|\le J$. Expanding the square we get $\norm{M_J f}^2=\langle f,Af\rangle$. The matrix
$A$ is symmetric. We bound its largest eigenvalue by counting walks.

Fix a positive integer $s$. A walk of length $s$ starting at $x\in S$ is specified by $s$ pairs of
integers $(a_i,b_i)$ as above. At step $i$ we multiply the current element by $a_i/b_i$ modulo $p$, and
require the result to be in $S$. Consider also the product of the same fractions over $\Q$.

If we knew the rational product, there would be at most $n^{o(1)}J^s$ choices of the walk. Indeed, the
unreduced numerator and denominator both have magnitude at most $J^s$. They are determined by their
reduced values and a common multiplier of magnitude at most $J^s$, and each has only $n^{o(1)}$ ordered
factorizations. The problem is that if $s$ is large, the endpoints of the walk need not determine the
rational product.

To overcome this, end the first part of the walk as soon as the height of the product exceeds $n^4$.
Start a new part, resetting the product to one, and continue in the same way. The height at the end of
each part is at most $Jn^4$. As $2(Jn^4)^2<p$, the endpoints of each part determine its rational
product.

For a part of length $i$ that ended by exceeding height $n^4$, the common multiplier has magnitude at
most $J^i/n^4$. Thus, even after summing over the at most $n^4$ possible endpoints, we have at most
$n^{o(1)}J^i$ choices given its starting point. Only for the last part, which may end before exceeding
height $n^4$, do we lose a factor of $n^4$. There are at most $2^s$ ways of dividing the walk into
parts. Consequently, every row sum of $A^s$ is at most $n^{4+o(1)}J^s$.

It follows that the largest eigenvalue of $A$ is at most $n^{4/s+o(1)}J$. Taking $s$ arbitrarily large
proves the bound. The bound for $M_J^*$ is identical, as interchanging the numerator and denominator
gives the same matrix.
\end{proof}

\section{Shortening the progressions}\label{shorten}

We now prove Lemma~\ref{short}. Recall that $L$ may be as large as $p/n$ and that we make no upper bound
assumption on $p$. We want to find, for many differences $d$, a large subset of $J_d$ contained in an
arithmetic progression of length polynomial in $n$. Here and throughout this section, a progression
containing \emph{positions} is a progression over the integers.

We first explain why this suffices. Suppose that for $\gs nL$ differences we found $\gs K$ positions in
a progression of length at most $n^{10}$. For each $d$, trim this progression to start and end at the
first and last retained positions. Group the resulting lengths by rounding them up to the next power of
two, capped at $n^{10}$. For some $V$ we still have $\gs nL$ differences. If the progression of
positions is $a_d+b_d[V]$, possibly padded at the end, then $1\le b_d=O(L/V)$ and the retained keys
belong to
\[
                       (c_d+a_d d)+(b_d d)[V].
\]
Given the new common difference $b_d d$, each choice of $b_d$ determines $d$. Thus we have $\gs
nL/(L/V)=nV$ distinct new differences. We will use this observation again in Section~\ref{recover}.

Our proof proceeds in two steps. By considering four keys at a time we show that we can represent the
occupied positions by points in the plane. By considering three keys at a time we show that many pairs
of these points lie on lines containing many of the points. This will imply that one line contains $\gs
K$ points. We keep the positions corresponding to the points on this line.

\subsection{Short integer relations}

Fix distinct keys $x_0,\ldots,x_s$ for $s=2$ or $3$. For how many differences $d$ can they all occur in
a progression of length $W$? If they occur at positions $t_0,\ldots,t_s$, then
\[
             (x_i-x_0)/d=t_i-t_0\in[-W,W]\pmod p,\qquad 1\le i\le s .
\]
For a random $d$, each of these $s$ events has probability $O(W/p)$. The following claim says that we
can multiply these probabilities, up to a constant factor, unless there is a short integer relation
between the differences.

\begin{claim}\label{relation}
For $s\in\{2,3\}$ and $1\le W\le p/n$, there are at most $O(W^s/p^{s-1})$ choices of $d$ as above, unless
\begin{equation}\label{character}
           \sum_{i=1}^s a_i(x_i-x_0)=0\quad\text{in }\F_p,\qquad
                0<\max_i|a_i|\le p/(10W)
\end{equation}
for some integers $a_1,\ldots,a_s$. In the latter case $\sum_{i=1}^s a_i(t_i-t_0)=0$ over the integers
for every such occurrence.
\end{claim}

\begin{proof}
Let $R=\lfloor p/(10W)\rfloor$ and put
\[
         f(u)=\frac1{R^2}\left|\sum_{j=0}^{R-1}\exp(2\pi\mathrm{i}ju/p)\right|^2.
\]
If $|u|\le W$ then $f(u)\ge1/4$, as every summand has real part at least $1/2$. On the other hand,
if~\eqref{character} does not hold then
\[
                 \sum_{b\in\F_p}\prod_{i=1}^s f(b(x_i-x_0))
                         = p/R^s .
\]
Indeed, expand the squares and sum over $b$. By orthogonality, a term can contribute only if the
differences of the two indices in each square give a relation. Thus only the $R^s$ terms with equal
indices in every square contribute. Taking $b=1/d$ proves the bound. Finally, any relation as
in~\eqref{character} holds also for the positions modulo $p$, and hence over the integers since its
absolute value is at most $sp/10$.
\end{proof}

We also need a simple observation about divisors. A difference of two positions can be arbitrarily large
as a function of $n$. Nevertheless, after discarding $o(nL)$ differences $d$ we can assume that
\begin{equation}\label{div}
               \tau_0(|t-u|)\le n^{o(1)}\qquad\text{for all distinct } t,u\in J_d,
\end{equation}
where $\tau_0(v)$ counts the positive divisors of $v$ up to $n^9$. For any fixed positive integer $r$,
\[
 \sum_{t=1}^L \tau_0(t)^r
 \le L\sum_{1\le b_1,\ldots,b_r\le n^9}\frac{1}{\operatorname{lcm}(b_1,\ldots,b_r)}
 \le L\sum_{m\le n^{9r}}\frac{\tau(m)^r}{m}\le L n^{o(1)}.
\]
We grouped tuples by their least common multiple and used the divisor bound from Section~\ref{triples}.
For any fixed $\eta>0$, taking $r>3/\eta$ shows that fewer than $L/n^3$ values of $t$ have
$\tau_0(t)>n^\eta$. Each such $t$ rules out at most $n^2$ differences $d$, as $d=(y-x)/t$ for some pair
of keys. Taking $\eta$ to zero sufficiently slowly gives~\eqref{div}.

In particular, suppose that for two fixed distinct positions $u,v\in J_d$ we have $\gs K$ positions
$t\in J_d$ for which $(t-u)/(v-u)$ has height at most $n^9$. Each reduced denominator divides $|v-u|$.
By~\eqref{div} some denominator $b$ occurs $\gs K$ times. All these positions belong to
\[
                    u+\frac{|v-u|}{b}\big([-n^9,n^9]\cap\Z\big),
\]
a progression of length at most $n^{10}$. Thus, it suffices to find such $u,v$ for $\gs nL$ differences.

\subsection{Representing the positions by points in the plane}

Consider the $\Theta(nLK^4)$ choices of a difference $d$ and four distinct keys in $B_d$. By
Claim~\ref{relation} with $W=L$, at most
\[
                    O(n^4 L^3/p^2)=O(n^2L)=o(nLK^4)
\]
of these choices fail to give a relation
\begin{equation}\label{four}
       a_1(t_1-t_0)+a_2(t_2-t_0)+a_3(t_3-t_0)=0,\qquad
                        0<\max_i|a_i|\le n^2 .
\end{equation}
Here we used $p/(2n^2)\le L\le p/n$ and $K\ge n^{1/4+\eps}$. Consequently, for all but $o(nL)$
differences $d$, at least half the ordered triples of distinct positions $t_0,t_1,t_2\in J_d$ can be
extended to a quadruple satisfying~\eqref{four} in at least $K/2$ ways.

Fix such a $d$. If for all these triples $(t_2-t_0)/(t_1-t_0)$ has height at most $n^9$, fix $t_0,t_1$
occurring in $\Omega(K)$ of them. By the preceding observation we are done for this $d$.

Otherwise fix one of these triples for which the height is larger than $n^9$. Write $h_1=t_1-t_0$ and
$h_2=t_2-t_0$. By the choice of the triple,
\begin{equation}\label{independent}
             Ah_1+Bh_2=0,\quad A,B\in\Z,\quad |A|,|B|\le n^9
                     \quad\Longrightarrow\quad A=B=0 .
\end{equation}
For each of the at least $K/2$ choices of $t=t_3$ in~\eqref{four}, we must have $a_3\ne0$. Represent $t$
by the point
\[
          (\xi_t,\zeta_t)=(-a_1/a_3,-a_2/a_3),\qquad
                        t=t_0+\xi_t h_1+\zeta_t h_2 .
\]
Choose one such representation per position. Distinct positions give distinct points.

The advantage of this representation is that short relations among three positions give collinear
points. Indeed, suppose
\[
               a(t-u)+b(t-v)=0,\qquad 0<\max\{|a|,|b|\}\le n^{5/2}.
\]
Substituting the three representations and clearing the three denominators gives a relation on $h_1,h_2$
with integer coefficients of magnitude at most $4n^{5/2}(n^2)^3<n^9$. By~\eqref{independent} both
coefficients vanish. Thus the same relation holds in both coordinates.

Conversely, suppose a line contains $\gs K$ points. Fix the positions $u,v$ of two of them. For every
other position $t$ on this line we have
\[
                 \frac{t-u}{v-u}=\frac{\xi_t-\xi_u}{\xi_v-\xi_u}
\]
if $\xi_v\ne\xi_u$, and the analogous equality for the second coordinate otherwise. The ratio has height
at most $2n^6$ by clearing the three denominators. Hence this line gives the desired short progression.

\subsection{Finding a line containing many points}

If the first case already gave short progressions for half of our differences, we are done. Otherwise we
obtained planar point sets for $\Omega(nL)$ differences. Keep only the represented positions for each
such $d$. We would like to repeat the counting argument for quadruples with triples instead. Using
Claim~\ref{relation} directly would give an upper bound of $O(n^3L^2/p)$ on the number of exceptions.
For $L$ close to $p/n$ this can be larger than the total number of triples, which is only $O(nLK^3)$.

To save the missing factor, we again group positions modulo primes. This time we use primes of order
$n^{1/4}$, so that the typical group still contains polynomially many keys. Put $Q=\lfloor
n^{1/4}\rfloor$. For each of our differences $d$ and each prime $q\in[Q/16,Q]$, partition the
represented positions modulo $q$. Discard groups of size less than $K/(4Q)$, losing at most $K/4$
positions per partition. Among the remaining groups, keep those of size in $[s,2s)$ for a power of two
$s$ maximizing the total number of retained positions, counted with multiplicity. Denoting the number of
these groups by $N$, we get
\begin{equation}\label{groups}
                        Ns\gs nLKQ,\qquad s\ge K/(8Q).
\end{equation}

\begin{claim}\label{collinear}
All but an $o(1)$ fraction of the ordered triples of distinct positions within these groups give
collinear points, counting a triple once per group containing it.
\end{claim}

\begin{proof}
The keys of each group belong to a progression of difference $e=qd$ and length at most $W=\lceil
16L/Q\rceil$. Call a triple bad if the corresponding points are not collinear. For a bad triple there
can be no relation as in~\eqref{character} for its three keys. Indeed $p/(10W)\le n^{5/2}$, and a
relation between the positions in the new progression holds also for the original positions, as we only
divided their differences by $q$. By Claim~\ref{relation}, the number of distinct choices of $(e,x,y,z)$
arising from bad triples is at most $O(n^3 W^2/p)$.

How often can we count the same $(e,x,y,z)$? The important observation is that for fixed $e$ and
distinct primes $q,q'$ there is at most one pair of groups, one for each prime, sharing any key. Indeed,
the original differences are $d=e/q$ and $d'=e/q'$. For any two common keys of the two original
progressions let $t,t'$ be the differences between their positions. Then $td=t'd'$, so $q't=qt'$ modulo
$p$. Since $2QL<p$, this equality holds over the integers. Thus $q\mid t$ and $q'\mid t'$, and all
common keys belong to a single group in each partition.

It follows that there are $O(nLQ^2)$ ordered pairs of intersecting groups with the same $e$, including
identical groups. Indeed, there are $O(nLQ)$ choices of $d,q$, and for each there are at most $Q$
choices of $q'$ and at most $Q$ identical pairs. Each pair of groups shares $O(s^3)$ triples. Thus, if
$m(e,x,y,z)$ counts the occurrences of a bad triple with these parameters, then $\sum
m(e,x,y,z)^2=O(nLQ^2s^3)$.

If a constant fraction of the triples were bad, Cauchy--Schwarz would give
\[
            (Ns^3)^2=O\left(\frac{n^3W^2}{p}\cdot nLQ^2s^3\right).
\]
Using~\eqref{groups} and $W=O(L/Q)$, we get
\[
       nLK^2s\ls n^3L^2/(pQ^2),\qquad
                  K^3Q\ls n^2L/p\le n ,
\]
contradicting $K\ge n^{1/4+\eps}$.
\end{proof}

We can now finish the proof of Lemma~\ref{short}. By Claim~\ref{collinear}, $\Omega(Ns^2)$ occurrences
of pairs of positions have at least $s/4$ choices of a third position in the same group giving a
collinear triple. For a fixed $d$ a pair can occur together only for primes dividing the difference of
its two positions. By~\eqref{div} there are $n^{o(1)}$ such primes. Hence, summed over all the drawings,
we have $\gs Ns^2\gs nLK^2$ distinct pairs lying on lines containing at least $s/4$ points.

For a set of at most $K$ points in the plane, the number of lines containing at least $j\ge2$ points is
$O(K^2/j^3+K/j)$ by the Szemer\'edi--Trotter theorem~\cite{ST}.\footnote{For completeness, suppose there
are $l$ such lines. Join consecutive points along each line. This gives a simple graph with $m\ge
(j-1)l$ edges and at most $l^2$ crossing pairs of edges. If $m<6K$ we are done. Otherwise, keep each
vertex independently with probability $r=6K/m$. Deleting one edge per remaining crossing gives a planar
graph, so $r^2m\le 3rK+r^4l^2$ by taking expectations. Thus $m^3=O(K^2l^2)$, which gives the bound.}
If the largest number of collinear points in the drawing for $d$ is $M_d$, summing over powers of two
starting at order $s$ bounds the number of pairs we counted in this drawing by
\[
                            O(K^2/s+K M_d).
\]
Since $s\ge n^\eps/8$, the sum of the first terms is $O(nLK^2/n^\eps)$. We conclude that $\sum_d M_d\gs
nLK$, and hence that $M_d\gs K$ for $\gs nL$ differences. As shown above, this proves Lemma~\ref{short}.

\section{Recovering the difference between two positions}\label{recover}

We prove Lemma~\ref{pairs}. We are given progressions of length $L\le n^{10}$, with $K\ge n^{1/5}$ keys
in each. Consider two keys $x,y$ in one of the progressions. Let $u=y-x$ and let $j$ be the position of
$y$ minus that of $x$. If the common difference is $e$ then $u=je$. We want to associate with every $u$
a short list of possible values of $j$ that suffices for almost all pairs.

Suppose that $u$ occurs also in a progression of difference $e'$, say $u=j'e'$. This allows us to move
from $e$ to $e'$ by multiplying by the rational number $j/j'$. If there are many possibilities for $j'$,
we can choose one that contributes a large factor to the denominator. Repeating this, we get a walk in
which the denominator of the product grows very quickly. On the other hand, we have only polynomially
many possible endpoints, and for products of bounded height the two endpoints determine the product. We
will get a contradiction by showing that each individual product of large height is very unlikely.

There is one problem with this argument. If all the occupied positions in a progression are multiples of
$b$, then whenever we enter this progression we add a factor of $b$ to the denominator, but as soon as
we leave it we cancel this factor. We start by taking care of such common divisors.

\subsection{Removing common divisors}

Fix $0<\eta<1/1000$ and let $\sigma=\eta/100$. We use lists of size at most $n^\eta$ and keep at least a
fraction $n^{-10\eta}$ of the keys in each progression. At the end we take $\eta$ arbitrarily small.

For each $d$, choose a residue class $a\bmod b$, with $0\le a<b\le n^{10}$, maximizing
\[
                           b^\eta |J_d\cap(a+b\Z)|.
\]
Keep the positions in this class and replace each of them by $(t-a)/b$. Denote the new set of positions
by $S_d$, and the new common difference by $e_d=bd$. Comparing with $b=1$, we get $|S_d|\ge
K/n^{10\eta}\ge n^{0.19}$. Furthermore, for $1\le m\le n^{10}$, every residue class modulo $m$ contains
at most $m^{-\eta}|S_d|$ elements of $S_d$. Indeed, compare with the corresponding residue class modulo
$bm$ before rescaling. If $bm>n^{10}$ the class contains at most one element, which also suffices.

For a random pair of positions this gives a bound of about $m^{-\eta}$ on the probability that their
difference is divisible by $m$. We will need an exponent independent of $\eta$, as we want a single
polynomial lower bound on $p$ that works for arbitrarily small $\eta$. We obtain one by making a small
exception.

\begin{claim}\label{divisibility}
Fix $d$ and choose an ordered pair of distinct elements of $S_d$ uniformly at random. Denote their
difference by $j$. We can declare a fraction of at most $(\log n)^{-10}$ of the pairs exceptional so
that for every $m\ge n^\sigma$,
\[
            \Pr[m\mid j\ \text{and the pair is not exceptional}]\le m^{-1/200}.
\]
\end{claim}

\begin{proof}
Let $S=S_d$. Call $m$ frequent if $\Pr[m\mid j]>m^{-1/200}$. We declare a pair exceptional if its
difference is divisible by any frequent $m\ge n^\sigma$. It suffices to show that for every interval
$[M,2M)$ with $n^\sigma\le M\le n^{10}$, the frequent integers in this interval account for at most a
$(\log n)^{-12}$ fraction of all pairs. We can then sum over $O(\log n)$ intervals.

Denote the set of frequent integers in this interval by $\mathcal M$. As every nonzero $j$ has at most
$n^{o(1)}$ divisors,
\[
              |\mathcal M|\le (2M)^{1/200}\sum_{m\in\mathcal M}\Pr[m\mid j]
                              \le M^{1/200} n^{o(1)} .
\]
Suppose a fraction $\delta\ge(\log n)^{-12}$ of the pairs have a difference divisible by some
$m\in\mathcal M$. We will use several such pairs sharing their first position $t$ to recover $t$ from
their other positions.

Let $s$ be the smallest integer with $M^s\ge n^{21}$, so $s\le\lceil21/\sigma\rceil$. Choose
$t,t_1,\ldots,t_s$ independently and uniformly from $S$. We claim that with probability at least
$(\delta/4)^{s+1}$ there are $m_1,\ldots,m_s\in\mathcal M$ such that
\[
        t\equiv t_i\pmod{m_i}\quad\text{for every }i,\qquad
                    \operatorname{lcm}(m_1,\ldots,m_s)>n^{10}.
\]
Indeed, with probability at least $\delta/2$ the first position $t$ has at least $\delta(|S|-1)/2$
possible partners. Given the choices so far, let $B$ be the least common multiple of the integers
already chosen, initially one. Among the partners exclude those for which $t_i-t$ is divisible by some
divisor of $B$ of size at least $\sqrt M$. By the residue class bound their fraction in $S$ is at most
\[
                          \tau(B)M^{-\eta/2}=o(\delta),
\]
as $B\le(2M)^s\le 2^s n^{31}$. With probability at least $\delta/4$ we choose a remaining partner. For
any corresponding $m_i$ we have $\gcd(m_i,B)<\sqrt M$, so the least common multiple increases by a
factor of at least $\sqrt M$. This proves the claim.

On the other hand, given $t_1,\ldots,t_s$ and $m_1,\ldots,m_s$ as above there is at most one possible
$t\in[n^{10}]$, since any two solutions differ by a multiple of the least common multiple. Thus the
probability is at most
\[
                    \frac{|\mathcal M|^s}{|S|}
                        \le n^{31/200-0.19+o(1)} ,
\]
a contradiction as $s$ is bounded in terms of $\eta$.
\end{proof}

\subsection{A random walk on the progressions}

Make a bipartite multigraph. On the left we have the original differences $d$, each with its new common
difference $e_d$. We keep these vertices distinct even when the new common differences coincide. On the
right we have the nonzero differences $u\in X-X$ that occur in at least one of the retained sets. For
each ordered pair of distinct retained keys $x,y$ of $B_d$, put an edge from $d$ to $u=y-x$, labelled by
the difference $j$ between their new positions. Thus
\[
                              u=j e_d .
\]
Give the edges at each left vertex equal weights summing to one. For each $u$ put $j$ on its list if the
edges labelled $j$ have at least an $n^{-\eta}$ fraction of the total weight at $u$. Clearly each list
has size at most $n^\eta$.

\begin{claim}\label{listed}
The fraction of the total edge weight on edges whose label is missing from the corresponding list is at
most $2(\log n)^{-8}$.
\end{claim}

\begin{proof}
Keep only the edges whose label is missing and whose pair is not exceptional in
Claim~\ref{divisibility}. If the claim is false these edges have more than a $(\log n)^{-8}$ fraction of
the original weight. Repeatedly remove vertices on either side whose remaining incident weight is less
than a $(\log n)^{-8}/3$ fraction of their original incident weight. Some edges remain, since the sum of
the original incident weights on each side is the total original edge weight.

On the remaining graph, start at a random left vertex with probability proportional to its remaining
incident weight. At each move choose an incident edge with probability proportional to its remaining
weight. Count two moves, from left to right and back to the left, as one step. A walk of any given
number of steps has the same probability as its reverse. Indeed, multiplying the transition
probabilities and the initial probability gives the product of the edge weights divided by the total
remaining edge weight and the incident weights of all internal vertices, with multiplicity.

Write $e_0,\ldots,e_i$ for the successive common differences and $j_h,j'_h$ for the labels used in step
$h$. The right vertex in this step is $u_h=j_he_{h-1}=j'_he_h$. Consider the rational product
\[
                         R_i=\prod_{h=1}^i\frac{j_h}{j'_h},
                  \qquad R_i=e_i/e_0\pmod p.
\]
Write $R_0=1$. The following two bounds hold conditional on the entire walk up to the respective move.
Here $C=3(\log n)^8$.
\begin{itemize}
\item On the move out of a left vertex, $\Pr[m\mid j_h]\le C m^{-1/200}$ for each $m\ge n^\sigma$, by
Claim~\ref{divisibility}.
\item On the move out of a right vertex, $\Pr[j'_h=j]\le Cn^{-\eta}$ for each $j$, by the choice of the lists.
\end{itemize}
The factor of $C$ accounts for the edges we removed at the current vertex.

\paragraph{The denominator grows.}
Run the walk for $s=\lceil10000/\eta\rceil$ steps. In the following applications of the divisor bound
all integers have magnitude at most $n^{10s}$, and $s$ is fixed.

Suppose that the denominator of $R_{h-1}$ in lowest terms is $B$. The probability that multiplication by
$j_h$ cancels a factor larger than $n^\sigma$ from $B$ is at most $\tau(B)C n^{-\sigma/200}=o(1)$, by
the first bound. Next write $R_{h-1}j_h=A'/B'$ in lowest terms. Division by $j'_h$ increases the
denominator by a factor of
\[
                          |j'_h|/\gcd(|j'_h|,|A'|).
\]
There are at most $2\tau(|A'|)n^{\eta/2}$ choices of $j'_h$ for which this factor is less than
$n^{\eta/2}$, as we can specify the gcd and the signed quotient. By the second bound these choices have
total probability $o(1)$.

Thus, with probability $1-o(1)$, at each step the denominator grows by a factor of at least
$n^{\eta/2-\sigma}$. In particular the height of $R_i$ exceeds $n^{4000}$ for some $i\le s$. At the
first such step the height is at most $n^{4010}$.

\paragraph{The endpoints determine the product.}
Fix $i\le s$. We show that the probability that the height of $R_i$ is in $(n^{4000},n^{4010}]$ is
$o(1)$. This will contradict the preceding paragraph by summing over $i$.

First consider the case that the numerator has absolute value larger than $n^{4000}$. Fix the starting
vertex. There are at most $2n^{12}$ possible values of $e_i$, since each is the difference of two keys
divided by a nonzero integer of magnitude at most $n^{10}$. Each such value specifies at most one
rational number of height at most $n^{4010}$ equal to $e_i/e_0$ modulo $p$, as $2n^{8020}<p$.

Let $A>n^{4000}$ be the absolute value of the numerator of one such candidate. To obtain this product we
must have $A\mid j_1\cdots j_i$. Hence we can write $A=a_1\cdots a_i$ with positive integers $a_h$
satisfying $a_h\mid j_h$ for all $h$. There are only $n^{o(1)}$ such factorizations to consider. For
each fixed factorization, using the first probability bound successively, the probability that all the
divisibilities hold is at most
\[
        \prod_{h:\,a_h\ge n^\sigma} C a_h^{-1/200}
               \le C^i(n^{\sigma i}/A)^{1/200}.
\]
Here we have conditioned only on the starting vertex. Taking a union bound over the candidates and
factorizations gives a probability of at most
\[
                     n^{12+(101-4000)/200+o(1)}=o(1),
\]
as $\sigma s\le101$. By reversing the first $i$ steps of the walk, the same bound holds when the
denominator exceeds $n^{4000}$, since reversal replaces $R_i$ by its reciprocal. This proves the claim.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{pairs}]
Return to the full graph and mark the pairs whose labels are missing from their lists. By
Claim~\ref{listed}, in at least half of the progressions the fraction of marked pairs is at most $(\log
n)^{-5}$. Keep these progressions. Group them according to the size of $S_d$ and the length spanned by
$S_d$, using intervals of the form $[2^i,2^{i+1})$ for each of the two parameters. There are only
$O(\log^2 n)$ choices of two intervals. Keep a most frequent choice and trim each $S_d$ to the same size
$k$ by deleting at most half its elements. Let $V$ be the maximum of the lengths before this last
deletion.

As at the beginning of Section~\ref{shorten}, we have $V\le L$ and $\gs nV$ distinct new differences.
Keep one progression for each. At most $4k^2/(\log n)^5$ pairs are marked in each. Every unmarked pair
$x,y$ determines the common difference up to $n^\eta$ possibilities, since it is $(y-x)/j$ for some $j$
on the list for $y-x$. Finally, $k\ge K/(2n^{10\eta})$. As the argument works for every fixed $\eta>0$
sufficiently small, we may take $\eta$ tending to zero sufficiently slowly. This proves the lemma.
\end{proof}

This completes the proof of Theorem~\ref{hash}.

\clearpage
\section{A corollary for arithmetic Kakeya}\label{kakeya}

Following Green and Ruzsa~\cite{GR}, let $F_K(D)$ denote the minimum size of a set of integers
containing a $K$-term arithmetic progression of common difference $d$ for every $d\in\{1,\ldots,D\}$. As
observed in~\cite[Proposition~3.6]{Z}, an upper bound on the expected maximum load of linear hashing
implies a lower bound on $F_K(D)$. We include the short argument, with a small modification allowing us
to use an arbitrarily large prime.

\begin{corollary}
For $K,D\ge2$, as $D$ tends to infinity,
\[
               F_K(D)\ge D^{-o(1)}\min\{K^4,D^{4/5}\}.
\]
In particular, $F_{\lceil D^{1/5}\rceil}(D)\ge D^{4/5-o(1)}$.
\end{corollary}

\begin{proof}
Let $X$ be such a set of $n=F_K(D)$ integers. We may assume that $n\le D$, as otherwise the bound is
immediate. Choose a prime $p$ larger than $n^{10000}$, $D$ and the diameter of $X$, and hash the
elements of $X$ modulo $p$ into $n$ buckets.

Fix $a\ne0$. Among the $D+1$ residues $0,a/n,2a/n,\ldots,Da/n$ in $\F_p$, two are at circular distance
at most $p/(D+1)$. Thus $ad=jn$ modulo $p$ for some $1\le d\le D$ and some integer $j$ with $1\le |j|\le
p/(D+1)$. Consider the first $\min\{K,1+\lfloor D/n\rfloor\}$ keys in the progression of difference $d$.
After multiplication by $a$ and addition of $b$, they form a progression of difference $jn$ modulo $p$.
Before reduction modulo $p$ its span is at most $\lfloor D/n\rfloor |j|n<p$. Hence the reduction splits
it into at most two parts, each mapped to a single bucket modulo $n$.

Thus, for every $a\ne0$ the maximum load is at least $\frac12\min\{K,D/n\}$. Applying Theorem~\ref{hash}
we obtain $\min\{K,D/n\}\le n^{1/4+o(1)}$, which gives the claimed bound.
\end{proof}

For comparison, for $K=\lceil D^{1/5}\rceil$ the bound of Gilboa and Pinchasi~\cite[Theorem~1.1]{GP} for
progressions with arbitrary distinct positive common differences gives $D^{7/10-o(1)}$.

\end{document}